\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={The period growth of the first Grigorchuk group is superlinear},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\G}{\Gamma}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\sm}{\mathtt}
\newcommand{\LL}{L_1}
\newcommand{\LH}{L_7}
\newcommand{\ab}{\mathrm{ab}}

\begin{document}
\title[Period growth of the Grigorchuk group]{The period growth of the first Grigorchuk group is superlinear}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the arguments, proofs, code and \LaTeX{} source under the contributor's supervision.
OpenAI Codex found the upper bound.
Anthropic's Claude found the lifting strategy, proved a lower bound with cost $7.7$, wrote the initial programs and drafted the paper.
Codex reviewed the proofs, revised the checker, reduced the cost to $7.68$ and obtained the estimates between arbitrary scales and for words with nonzero abelianization.
Codex also formalized parts of the lower bound in Lean.
Both systems searched the literature.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $\pi(n)$ be the largest order of an element of word length at most $n$ in the first Grigorchuk group.
    We prove that for all integers $n\ge m\ge1$ the ratio $\pi(n)/\pi(m)$ lies between $c(n/m)^{1.02}$ and $C(n/m)^{1.17224}$.
    In particular, period growth is superlinear.
    The lower bound uses a finite strategy for lifting several sections simultaneously.
    A correction for adjacent letters allows an eightfold increase in order at a cost of at most $7.68$ in weighted length, up to an additive constant.
    We supply certificates and a checker.
    The upper bound uses weights determined by a quotient of order $16$ and a short history of the descent.
    We also obtain two-sided estimates for lawlessness growth restricted to words with nonzero abelianization.
\end{abstract}

\maketitle

\section{Introduction}

Let $\G=\langle a,b,c,d\rangle$ be the first Grigorchuk group \cite{Gr1980}.
It is an infinite group in which every element has finite order, a power of two.
Let $|g|$ be the word length with respect to $a,b,c,d$, and let
$$
    \pi(n)=\max\{\ord(g):|g|\le n\}
$$
be the \emph{period growth} of $\G$, also called torsion growth.
Grigorchuk introduced this function and proved the upper bound $Cn^9$ \cite[Section 4, Theorem 4.1]{Gr1984}.
Bartholdi and \v{S}uni\'k \cite[Theorem 7.7]{BaSu2001} improved the exponent to $3/2$.
The lower bound $cn^{1/2}$ goes back to Lysionok and Leonov, see \cite[pp.~193 and 197]{Leo1997} and \cite[Chapter 6, after Theorem 6.6]{BaGrSu2003}.
The general construction of \cite[Theorem 7.8]{BaSu2001}, based on an idea of Lysionok, gives the same exponent.
Indeed, for the periodic sequence $012012\ldots$ the successive returns to the first symbol are three places apart, so the parameter $r$ in that theorem is $3$ and $1/(r-1)=1/2$.
Its linear lower bound for $r=2$ concerns other groups.

We estimate the change in $\pi$ between any two radii.
Let $T$ be the unique positive root of $8T^3-45T^2-12T-4=0$ and put
$$
    r=T^{1/3},\qquad \kappa=\frac{\log 8}{\log(192/25)},\qquad
    \alpha=\frac{\log 2}{\log r}.
$$
Dividing the cubic by $T^3$ gives a strictly increasing function with a change of sign.
We have $\kappa=1.020024\ldots$ and $\alpha=1.172231\ldots$.

\begin{theorem}\label{thm:main}
    There exist $c,C>0$ such that for all integers $n\ge m\ge1$
    $$
        c\left(\frac{n}{m}\right)^\kappa
        \le \frac{\pi(n)}{\pi(m)}
        \le C\left(\frac{n}{m}\right)^\alpha .
    $$
\end{theorem}

Taking $m=1$ gives $c' n^\kappa\le\pi(n)\le C'n^\alpha$.
In particular $\kappa>51/50$ since $8^{50}25^{51}>192^{51}$.
The uniformity in $m$ also rules out arbitrarily large multiplicative intervals of linear growth with fixed comparison constants.
The estimates apply to any finite generating set, with possibly different constants.
Indeed, the two word metrics are comparable up to a constant factor, and the theorem bounds the change in $\pi$ under any fixed dilation.

For the upper bound we follow sections down the binary tree.
Each halving between nonterminal words gives a factor $r$ in a weighted length.
For the lower bound we lift a word of a prescribed type in two stages, increasing its order by a factor of at least eight.
A single word must produce prescribed outputs when read from several vertices.
We use a strategy in a finite game to make these readings compatible.
We can start at any scale by placing a fourth power in one branch of the tree.
Starting at the word $abacad$, the program gives the following examples.
The lengths refer to the constructed words, which need not be geodesic.
\begin{center}
    \begin{tabular}{lrrrrr}
        length of the word & $6$ & $66$ & $490$ & $3422$ & $23586$\\
        order & $2^4$ & $2^7$ & $2^{10}$ & $2^{13}$ & $2^{16}$
    \end{tabular}
\end{center}

\subsection{Power words and abelianization}
Fix an integer $k\ge2$.
The \emph{complexity} of a nontrivial word $w$ in the free group $F_k$ is the least sum $|g_1|+\dots+|g_k|$ over all $k$-tuples in $\G$ with $w(g_1,\dots,g_k)\ne1$.
Such a tuple exists since $\G$ satisfies no law.
Bradford \cite[Theorem 1.4 and Section 6]{Br2023} proved that the maximum $\mathcal A(n)$ of these complexities over nontrivial reduced words of length at most $n$ satisfies
$$
    c n^{2/3}\le\mathcal A(n)\le\exp(Cn).
$$
He conjectured that $\mathcal A$ grows faster than every polynomial.
Let $\mathcal A_{\ab}(n)$ denote the same maximum restricted to words with nonzero image in the abelianization of $F_k$.

\begin{corollary}\label{cor:law}
    For every $n\ge1$,
    $$
        \mathcal A_{\ab}(n)=\min\{\ell:\pi(\ell)>n\}.
    $$
    For all integers $n\ge m\ge1$ we have
    $$
        c\left(\frac{n}{m}\right)^{1/\alpha}
        \le\frac{\mathcal A_{\ab}(n)}{\mathcal A_{\ab}(m)}
        \le C\left(\frac{n}{m}\right)^{1/\kappa}.
    $$
    In particular $\mathcal A(n)\ge c n^{1/\alpha}$, where $1/\alpha=0.853073\ldots$, whereas $\mathcal A_{\ab}(n)=o(n)$.
\end{corollary}

\begin{proof}
    Write $F(n)=\min\{\ell:\pi(\ell)>n\}$.
    If the exponent sum of one variable is nonzero, its absolute value is at most $n$.
    Substituting an element of order greater than $n$ and length $F(n)$ for that variable and the identity for the others suffices.
    Conversely, take the word $x_1^{2^j}$ with $2^j\le n<2^{j+1}$.
    Its complexity is $F(n)$ because all orders are powers of two.
    This is the inverse relation for power words used in \cite[Section 2]{Br2023}.

    We have $n<\pi(F(n))\le C'n$.
    Indeed, if $F(n)>1$, apply Theorem \ref{thm:main} at $F(n)$ and $F(n)-1$, using $\pi(F(n)-1)\le n$.
    Otherwise $\pi(1)=2$ suffices.
    Thus $\pi(F(n))/\pi(F(m))$ is comparable to $n/m$.
    Applying the theorem at $F(n)$ and $F(m)$ gives both inequalities.
\end{proof}

\section{Notation}

\subsection{Sections}
The group $\G$ acts on finite binary words from the right.
The generator $a$ exchanges the first letters $0,1$, and $b,c,d$ fix the first letter.
For $g\in\G$ and a vertex $u$ let $g|_u$ be the section of $g$ at $u$, so that $(uw)g=(ug)(w\,g|_u)$ and
\begin{equation}\label{eq:cocycle}
    (gh)|_u=g|_u\;h|_{ug}.
\end{equation}
Writing sections at $0,1$ as pairs, we have $b=(a,c)$, $c=(a,d)$, $d=(1,b)$, and the sections of $a$ are trivial.
We put
$$
    \tau:b\mapsto c\mapsto d\mapsto b,\qquad h(b)=h(c)=a,\quad h(d)=1,
$$
so that each $x\in\{b,c,d\}$ has the sections $h(x)$ at $0$ and $\tau(x)$ at $1$.

Let $V=\{1,b,c,d\}$ be the Klein group and $F=\langle a\rangle*V$.
The relations of $F$ hold in $\G$, and they are respected by the formulas for the sections.
Therefore the elements of $F$ act on the tree and have sections in $F$.
For a nonempty list $x_1,\dots,x_k$ in $\{b,c,d\}$ we write
$$
    [x_1,\dots,x_k]=ax_1ax_2\cdots ax_k .
$$
We set $[\emptyset]=1$.
Every element of $F$ is conjugate to $1$, to one of the letters $a,b,c,d$, or to some $[x_1,\dots,x_k]$.
The first two cases will be called \emph{terminal}.

\subsection{A finite quotient}\label{sub:Q}
Let $D_4=\langle\eta,\delta\mid\eta^2,\delta^2,(\eta\delta)^4\rangle$ and let $C_2=\langle\beta\rangle$.
Let $K$ be the normal closure of $(ab)^2$ in $\G$.
By \cite[Proposition 1.25 and its proof]{BaGrSu2003}, $K$ has index $16$ and $\G$ is regular branch over $K$.
In $\G/K$ the image of $b$ is central, $c=bd$ and $(ad)^4=1$, the last relation following from $(ad)^2=(b,b)$.
Hence $Q=D_4\times C_2$ maps onto $\G/K$, by sending $\eta,\delta,\beta$ to the images of $a,d,b$, respectively.
Both groups have order $16$, so the map is an isomorphism.
Write $\lambda:\G\to Q$ for the resulting quotient map, also viewed as a map on $F$.

We use the following consequence of regular branching.
For all $k_0,k_1\in K$ there is an element of $K$ with sections $k_0$ and $k_1$ which fixes $0$ and $1$.
Consequently, for every $m$ and every choice of $k_u\in K$ for the vertices $u$ of level $m$, some element of $K$ fixes all these vertices and has the sections $k_u$.

The conjugacy classes of $Q$ will be numbered as follows.
For $g\in F$ let $A,B,D\in\{0,1\}$ be the parities of the numbers of the letters $a$, of the letters $b,c$, and of the letters $c,d$.
The class of $\lambda(g)$ gets the number $A+2B+4D$, increased by $8$ if $A=D=0$ and the component of $\lambda(g)$ in $D_4$ is $(\eta\delta)^2$.
We obtain the ten classes
$$
    0,1,2,3,4,5,6,7,8,10,
$$
and we call the number of the class of $\lambda(g)$ the \emph{type} of $g$.
The type is odd if and only if $g$ exchanges $0$ and $1$.

\section{The upper bound}\label{sec:upper}

\subsection{Descent}
Let $g=[x_1,\dots,x_k]$.
If $k$ is even, then $g$ fixes $0$ and $1$, and its order is the maximum of the orders of $g|_0$ and $g|_1$.
If $k$ is odd, then $g^2=(g_0,g_1)$ with $g_0,g_1$ conjugate, and $\ord(g)=2\ord(g_0)$.
In the first case we pass from $g$ to $g|_0$ or $g|_1$, and in the second to $g^2|_0$ or $g^2|_1$.
We perform only free and cyclic reductions in $F$, rotating the word if necessary to obtain a terminal word or a list.
We call this a \emph{step}, and a \emph{doubling step} when $k$ is odd.

\begin{lemma}\label{lem:graph}
    A step leads from an element of type $q$ to an element of type $q'$ only if $q'$ is listed below.
    \begin{center}
        \begin{tabular}{c|l@{\qquad}c|l}
            $q$ & $q'$ & $q$ & $q'$\\\hline
            $0$ & $0,7,8$ & $5$ & $2$\\
            $1$ & $0$ & $6$ & $1,3,4,6$\\
            $2$ & $1,6$ & $7$ & $5$\\
            $3$ & $7$ & $8$ & $2,5,10$\\
            $4$ & $0,2,5,7,8,10$ & $10$ & $3,4$
        \end{tabular}
    \end{center}
\end{lemma}
\begin{proof}
    By \eqref{eq:cocycle} the triple $(\lambda(g),\lambda(g|_0),\lambda(g|_1))$ determines the triple of $gx$ for each generator $x$.
    Starting from the trivial triple we find all triples which occur.
    For each of them we take the classes of the last two entries if $A=0$, and of their products in both orders if $A=1$.
    In coordinates $\eta^A\beta^B\delta^D((\eta\delta)^2)^Z$, multiplication adds the four entries modulo two and adds $DA'$ to the last entry, where $A'$ is the first entry of the right factor.
    This gives $64$ triples and $24$ edges, checked by the program in Section \ref{sec:programs}.
\end{proof}

\subsection{Weights}
We split the types $7$ and $5$.
The type $7$ reached from $0$ is written $7^*$, and the type $5$ reached from $7^*$ is written $5^*$.
The possible next types are the same with and without the star.
We give each state $s$ a positive row $p_s$ of weights on $b,c,d$ and write $p_s(X)$ for their sum on a list $X$.
Set $r_s=r$ for odd types and $r_s=1$ otherwise.

Five rows are determined along the cycle
$$
    0\to 7^*\to 5^*\to 2\to 1\to 0.
$$
Put
$$
    p_0=\frac{12}{2T+5}(4T^2-17T-9,\ 2T+5,\ 5T-7).
$$
On each edge of this cycle, if $p_s=(B,C,D)$, set
$$
    r_s p_t=
    \begin{cases}
        (C+D,B+C,2C) &\text{for an even type},\\
        ((B+C+D)/2,B,C)&\text{for an odd type}.
    \end{cases}
$$
After one turn the row is again $p_0$ by the cubic equation for $T$.
The remaining rows are given by
$$
    \begin{array}{c|rrrrrrr}
        s & 3 & 4 & 5 & 6 & 7 & 8 & 10\\\hline
        b & 47 & 13 & 24 & 21 & 38 & 13 & 25\\
        c & 42 & 13 & 20 & 29 & 26 & 13 & 25\\
        d & 50 & 26 & 14 & 26 & 23 & 13 & 22
    \end{array}
$$

\begin{lemma}\label{lem:step}
    Let a step lead from a list $X$ in the state $s$ to a list $Y$ in the state $t$.
    Then $r_s\,p_t(Y)\le p_s(X)$.
\end{lemma}
\begin{proof}
    Let $X=(x_1,\dots,x_k)$ and $Y=(y_1,\dots,y_l)$.
    Before reduction the section is a product whose factors are $\tau(x_i)$ or $h(x_i)$.
    After the reduction each $y_j$ is a product of some of the factors $\tau(x_i)$, each of the $l$ letters $a$ is a product of an odd number of factors $h(x_i)=a$, and different letters use disjoint sets of factors.
    If a product of elements of $V$ equals $y\ne1$, then $y$ is one of the factors, or both other nontrivial elements of $V$ are.
    So for each $y_j$ we may choose a \emph{source}, which is either one letter $x$ with $\tau(x)=y_j$ or a pair of letters $u,v$ with $\{u,v,\tau^{-1}(y_j)\}=\{b,c,d\}$.
    For each letter $a$ of the result we choose one letter $z\in\{b,c\}$ of $X$ which contributes $a$.

    \emph{Even $k$.}
    The factors are alternately of the form $\tau(x_i)$ and $h(x_i)$, on two disjoint sets of $k/2$ positions.
    Assume that there are $l_1$ sources with one letter and $l_2$ with two letters.
    Then $l_1+2l_2\le k/2$ and $l=l_1+l_2$.
    So on the second set of positions we can choose the $l$ letters $z$ and additionally one position for each source with two letters.
    Hence we can assign disjoint parts of $X$ to the letters $y$ of $Y$ so that the part of $y$ is
    \begin{equation}\label{eq:even}
        xz\quad\text{or}\quad uvzw,\qquad z\in\{b,c\},\ w\in\{b,c,d\}.
    \end{equation}

    \emph{Odd $k$.}
    Now each position contributes one factor $\tau(x_i)$ and one factor $h(x_i)$.
    Let $n_1$ be the number of the sources $b$ and $c$, let $n_2$ be the number of the sources $d$, and let $n_3$ be the number of the pairs, $m$ of them being $bc$.
    Let $m'$ be the number of the letters $b,c$ of $X$ which are not in the sources.
    The letters $b,c$ of $X$ contribute all the letters $a$, so
    $$
        n_1+n_2+n_3=l\le n_1+n_3+m+m' ,
    $$
    and $n_2\le m+m'$.
    We can therefore join each source $d$ with a different unused letter $b$ or $c$, or with a different source $bc$.
    The disjoint parts of $X$ and the corresponding parts of $Y$ are
    \begin{equation}\label{eq:odd}
        \begin{gathered}
            b\to c,\quad c\to d,\quad cd\to c,\quad bd\to d,\quad bc\to b,\\
            db\to b,\quad dc\to b,\quad dbc\to bb .
        \end{gathered}
    \end{equation}

    It remains to check the inequality $r_s\,p_t(Y')\le p_s(X')$ for each part $X'\to Y'$ in \eqref{eq:even} or \eqref{eq:odd} and for each pair of states $s,t$ allowed by Lemma \ref{lem:graph}.
    The two row operations on the cycle come from taking equality for $cd,bc,cc$ in the even case and $dbc\to bb,b\to c,c\to d$ in the odd case.
    Here is the full arithmetic check, implemented with rational numbers.
    Multiply the rows by $r^3(2r^3+5)$ and reduce the differences modulo $8r^9-45r^6-12r^3-4$.
    Of the $528$ remainders, $24$ vanish.
    All others, as well as the scaled weights, are positive even on replacing $r$ in positive monomials by $1.8063453145$ and in negative ones by $1.8063453146$.
    The two rationals bracket $r$ by direct substitution.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem \ref{thm:main}]
    Take $|g|\le n$ and an integer $1\le m\le n$.
    Starting with a cyclic reduction of a shortest word for $g$, choose at each step a section of maximal order.
    Use an unstarred initial state.
    Stop at a terminal element or at a list of length $k$ with $2k\le m$.
    The final order is at most $\pi(m)$, and each doubling step accounts for a factor two.

    To see termination, let $p_{\min},p_{\max}$ be the extreme letter weights.
    After $j$ doubling steps between lists, Lemma \ref{lem:step} bounds the current list length by
    $$
        \frac{p_{\max}}{p_{\min}}\,\frac{n}{2r^j}.
    $$
    Moreover a step of even type at least halves the list length.
    Thus the process stops.
    If any step is taken, the last list before stopping still has length greater than $m/2$.
    Consequently $r^j<(p_{\max}/p_{\min})n/m$ up to that list, and at most one more doubling step is taken.
    This gives $\ord(g)\le 2((p_{\max}/p_{\min})n/m)^\alpha\pi(m)$.
\end{proof}

\section{The lower bound}\label{sec:lower}

\subsection{Reading a word several times}
The lower bound requires several readings of the same word.
If the vertices $e,eg,\dots,eg^{N-1}$ are different and $eg^N=e$, then
\begin{equation}\label{eq:order}
    \ord(g)=N\ord(g^N|_e)\cdot j\quad\text{for some integer }j\ge1.
\end{equation}
By \eqref{eq:cocycle}, with $u_s=eg^s$, the section is the product
\begin{equation}\label{eq:product}
    g^N|_e=g|_{u_0}\,g|_{u_1}\cdots g|_{u_{N-1}} .
\end{equation}
So the same word $g$ is read $N$ times, starting from the vertices $u_0,\dots,u_{N-1}$.

We use two kinds of such lifts.
In a lift of the kind $\sm{DN}$ we have $N=2$, and the vertices $u_0,u_1$ of level two are of the form $(i,j),(1-i,j')$.
In a lift of the kind $\sm{DDN}$ we have $N=4$, and $u_0,\dots,u_3$ are vertices of level three with four different prefixes of length two, such that $u_0,u_2$ have the same first letter, and so do $u_1,u_3$.
For such an orbit the number of distinct prefixes doubles at levels marked by $\sm D$ and stays unchanged at a level marked by $\sm N$.
A tuple $u=(u_0,\dots,u_{N-1})$ of this form is called a \emph{frame}.

\subsection{Two lengths}
For a list $v$ let $b_v,c_v,d_v$ be its letter counts and $J(v)$ the number of adjacent pairs $cd$ or $dc$, without joining the ends.
Put
\begin{align*}
    \LL(v)&=81b_v+113(c_v+d_v)-3J(v),\\
    \LH(v)&=194b_v+304c_v+162d_v.
\end{align*}
Both are comparable to the ordinary length.
The correction in $\LL$ is useful because the output of one lift is the input of the next.
Only one pair crosses a cut between two consecutive blocks.

\begin{proposition}\label{prop:lift}
    Let $v$ be a list and let $A=192/25$.
    There is a constant $C$, independent of $v$, with the following properties.
    \begin{enumerate}
        \item[(a)] If $[v]$ has type $1$, there is a list $v'$ of type $7$ with
        $$
            \ord[v']\ge4\ord[v],\qquad \LH(v')\le A\LL(v)+C.
        $$
        \item[(b)] If $[v]$ has type $7$, there is a list $v'$ of type $1$ with
        $$
            \ord[v']\ge2\ord[v],\qquad \LL(v')\le\LH(v)+C.
        $$
    \end{enumerate}
    The type of a list is the type of the element it represents.
\end{proposition}

\begin{proof}[Proof of the lower bound in Theorem \ref{thm:main}]
    We first make a starting list of type $1$ at any given scale $m$.
    Choose $h$ with $|h|\le m$ and $\ord(h)=\pi(m)$.
    Since $Q$ has exponent four, $h^4\in K$.
    By regular branching there is $k\in K$ fixing the first level with sections $(h^4,1)$, and $|k|\le C_0 m$.
    Indeed the map $x\mapsto(x,1)$ from $K$ into $\G$ is a homomorphism, and $K$ has finite index.
    More explicitly, rewriting a word using a fixed finite set of coset representatives gives at most one Schreier generator per letter, and the images of these generators have bounded length.

    Now $ka$ has type $1$ and $(ka)^2=(h^4,h^4)$.
    Thus $\ord(ka)=2\ord(h^4)\ge\pi(m)/2$.
    If $\pi(m)>4$, cyclic reduction gives a nonterminal list of type $1$.
    If $\pi(m)\le4$, use $[b,c,d]$, which has type $1$ and order at least two.
    In both cases $\LL$ of the starting list is at most $C_1m$.

    Alternating (a) and (b) for $j$ rounds gives order at least $8^j\pi(m)/2$ and $\LL$ at most $C_2 A^j m$, by summing a geometric series.
    Thus a word of length at most $D A^j m$ realizes this order bound, with $D\ge1$ independent of $j,m$.
    If $n\ge Dm$, take the largest $j$ with $D A^j m\le n$ and use $A^\kappa=8$.
    If $n<Dm$, monotonicity suffices.
\end{proof}

We prove Proposition \ref{prop:lift} using $\sm{DDN}$ in (a) and $\sm{DN}$ in (b).

\subsection{States and demands}\label{sub:states}
A \emph{state} is a pair $\sigma=(u,f)$, where $u$ is a frame and $f\in\{1,a,b,c,d\}^N$.
A \emph{demand} is an element $\beta\in\{b,c,d\}^N$.
We say that a list $z=(z_1,\dots,z_n)$ \emph{realizes} the demand $\beta$ from $\sigma=(u,f)$ to $\sigma'=(u',f')$ if for $0\le s<N$
\begin{equation}\label{eq:realize}
    u_s[z]=u'_s\qquad\text{and}\qquad f_s\,[z]|_{u_s}=a\beta_s\,f'_s\quad\text{in }F .
\end{equation}
Thus $f_s$ is what the reading number $s$ has produced in excess so far, and each reading has to produce the next letter $\beta_s$, preceded by $a$.
All readings use the same word $[z]$.

Consider a sequence of demands.
At each step we choose a realizing list and pass to the resulting state.
For reading $s$ let $X_s$ be the list of successive demands in that coordinate, and let $z$ be the concatenation of the realizing lists.

\begin{lemma}\label{lem:game}
    For each kind there is a nonempty finite set $S$ of states and a strategy which, from any state in $S$, answers any sequence of demands and stays in $S$.
    For every finite play we have
    \begin{align*}
        25\LH(z)&\le192\sum_{s=0}^3\LL(X_s)+52342 &&(\sm{DDN}),\\
        \LL(z)&\le\sum_{s=0}^1\LH(X_s)+255 &&(\sm{DN}).
    \end{align*}
\end{lemma}

\begin{proof}[Computer-assisted proof]
    The supplied certificates specify $S$ and the moves.
    A simultaneous cyclic rotation of the readings preserves \eqref{eq:realize}.
    Each orbit of states has $N$ elements because the vertices are distinct.
    The following counts are checked by the program of Section \ref{sec:programs}.
    \begin{center}
        \begin{tabular}{c|rrrr}
            & states & orbits & demands per state & stored moves\\\hline
            $\sm{DN}$ & 26 & 13 & 9 & 117\\
            $\sm{DDN}$ & 8584 & 2146 & 81 & 173826
        \end{tabular}
    \end{center}
    For one representative of each orbit and every demand the file gives a nonempty list and a target state.
    The checker computes the sections directly from the generators and verifies both equalities in \eqref{eq:realize} by reduction in $F$.
    To move from an arbitrary state, rotate the state and demand to the stored representative, use its list and rotate the target back.

    To check costs, give each edge the increment of the left side minus that of the sum on the right, omitting the additive constant.
    For $\sm{DN}$ we remember the last output letter.
    For $\sm{DDN}$ we remember the last demand in each reading.
    In both cases initialize every remembered letter to $b$.
    Appending $x$ after $y$ costs $81$ for $x=b$ and $113$ otherwise in $\LL$, with a discount of $3$ if $yx=cd$ or $dc$.
    Thus initialization gives exactly the desired cost for the first letter.
    When rotating to a representative we also rotate the four remembered inputs in $\sm{DDN}$.
    The single remembered output in $\sm{DN}$ is unchanged.

    Take the graph of representatives with these memories.
    Include all initial vertices and all targets of moves.
    This suffices since the updated memory is independent of the old one.
    For each edge $i\to j$ let $c_{ij}$ be its cost, distinguishing parallel edges.
    Starting at $\varphi_0=0$ on this graph, compute
    $$
        \varphi_{k+1}(i)=\max\big(\{0\}\cup\{c_{ij}+\varphi_k(j):i\to j\}\big).
    $$
    The checker obtains the following data using only integers.
    \begin{center}
        \begin{tabular}{c|rrrr}
            & vertices & edges & first $k$ with $\varphi_{k+1}=\varphi_k$ & $\max \varphi_k$\\\hline
            $\sm{DN}$ & 19 & 171 & 3 & 255\\
            $\sm{DDN}$ & 14794 & 1198314 & 27 & 52342
        \end{tabular}
    \end{center}
    It verifies $c_{ij}+\varphi_k(j)\le \varphi_k(i)$ separately for every edge.
    Summing along a play gives the assertions, since $\varphi_k\ge0$.
\end{proof}

\subsection{Closing the orbit}
Applying Lemma \ref{lem:game} many times, we produce the consecutive letters of $N$ long lists.
At the end the frame must be carried to its cyclic shift.
The next lemma shows how to choose the starting state from the quotient images of the prescribed sections.

\begin{lemma}\label{lem:close}
    Let $S$ be the set from Lemma \ref{lem:game}, and let $V_0,\dots,V_{N-1}\in\G$ be such that $V_0\cdots V_{N-1}$ has type $1$ for the kind $\sm{DDN}$ or type $7$ for the kind $\sm{DN}$.
    Then there are $\sigma=(u,f)\in S$ and $g\in\G$ such that for $0\le s<N$, with indices modulo $N$,
    \begin{equation}\label{eq:close}
        u_sg=u_{s+1}\qquad\text{and}\qquad f_s\,g|_{u_s}=V_s\,f_{s+1} .
    \end{equation}
    Moreover, $g$ can be chosen of type $7$ for $\sm{DDN}$ and of type $1$ for $\sm{DN}$.
\end{lemma}
\begin{proof}
    Let $m$ be the level of the vertices $u_s$.
    Suppose that $\sigma\in S$ and $g_0\in\G$ satisfy the first part of \eqref{eq:close}, and the second part after applying $\lambda$ to both sides.
    Then $k_s=f_s^{-1}V_sf_{s+1}(g_0|_{u_s})^{-1}\in K$.
    By Section \ref{sub:Q} there is $k\in K$ which fixes the vertices of level $m$ and has the section $k_s$ at $u_s$.
    The element $g=kg_0$ satisfies \eqref{eq:close} and has the same type as $g_0$.

    So it suffices to find $\sigma$ and $g_0$, and only the images $\lambda(V_s)\in Q$ matter.
    The action of $g_0$ on the level $m$ and the images in $Q$ of the sections of $g_0$ at this level range over a finite group, generated by four known elements.
    It has $2^{10}$ elements for $\sm{DN}$ and $2^{18}$ elements for $\sm{DDN}$.
    The program goes through this group and checks that all $32$, respectively $8192$, tuples $(\lambda(V_s))$ with the required type of the product are realized, always with $g_0$ of the stated type.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:lift}]
    Write the length of $v$ as $k=Nt+e$ with $0\le e<N$.
    We cut $[v]$ into $N$ consecutive parts $V_0\cdots V_{N-1}=[v]$, where $V_s$ has $t+1$ letters from $v$ for $s<e$ and $t$ letters for $s\ge e$.
    Take $\sigma=(u,f)$ and $g$ from Lemma \ref{lem:close}.
    Starting from $\sigma$, we use Lemma \ref{lem:game} $t$ times.
    The demand number $i$ consists of the letters number $i$ of all the parts.
    Joining the lists we get a list $z$ and a state $\sigma'=(u',f')\in S$ with
    \begin{equation}\label{eq:main}
        u_s[z]=u'_s,\qquad f_s\,[z]|_{u_s}=P_sf'_s,
    \end{equation}
    where $P_s$ is the product of the first $t$ blocks $av_i$ of $V_s$, and $V_s=P_sR_s$ with $R_s=1$ or $R_s=av_i$.
    The lists $X_s$ of Lemma \ref{lem:game} are exactly the prefixes defining $P_s$.
    Cutting the original list into $N$ parts removes at most $N-1$ discounts.
    Deleting the last letter of a part cannot increase either length.
    Thus in case (a) we have $\sum_s\LL(X_s)\le\LL(v)+9$, and in case (b) $\sum_s\LH(X_s)\le\LH(v)$.
    The bounds of the proposition therefore hold for $z$ up to an additive constant.

    The element $g'=[z]^{-1}g$ satisfies
    \begin{equation}\label{eq:rest}
        u'_sg'=u_{s+1},\qquad g'|_{u'_s}=(f'_s)^{-1}R_sf_{s+1}\qquad(0\le s<N).
    \end{equation}
    The image $\lambda(g')$ and the data $\sigma,\sigma',R_0,\dots,R_{N-1}$ in \eqref{eq:rest} take finitely many values.
    For each value for which there is a solution we fix one solution.
    Hence we may replace $g'$ by an element whose length is bounded by a constant independent of $v$.
    Then $g=[z]g'$ still satisfies \eqref{eq:close} and has the same type.

    By \eqref{eq:close} the vertices $u_s$ form an orbit of $g$ with $N$ elements, and by \eqref{eq:product}
    $$
        g^N|_{u_0}=f_0^{-1}\,V_0V_1\cdots V_{N-1}\,f_0 ,
    $$
    which is conjugate to $[v]$.
    By \eqref{eq:order} we get $\ord(g)\ge N\ord[v]$.
    Since the type of $g$ is odd, $g$ is conjugate in $\G$ to $a$ or to a list $[v']$ of odd length.
    The first case is impossible, because $[v]\ne1$ by its type, and so $\ord(g)\ge N\ord[v]\ge4$.
    We get $[v']$ from the word $[z]g'$ by free and cyclic reductions in $F$.
    Give $a$ weight zero.
    For $\LH$ the letter weights satisfy the triangle inequalities on $V$.
    For $\LL$ the undiscounted weight drops by at least $81$ whenever two nontrivial letters of $V$ are merged or deleted in a reduction.
    Count discounts cyclically on the sequence of $V$-letters, ignoring $a$.
    At most three discounts are lost in such a reduction, while cancelling two letters $a$ has no effect.
    Cyclic and ordinary costs of a list differ by at most $3$.
    Since the appended word for $g'$ has bounded length, the respective costs of $v'$ exceed those of $z$ by at most a constant.
    This proves both estimates.
\end{proof}

\section{The programs and further remarks}\label{sec:programs}

The directory \texttt{anc} contains two certificates, a Python checker and a partial Lean formalization.
From this directory the command
\begin{center}
    \texttt{python3 period\_check.py DN.tsv DDN-1.tsv DDN-2.tsv}
\end{center}
checks all finite computations in the proofs, using Python 3.10 or later with its standard library.
The optional argument \texttt{--examples} also generates the five examples in the introduction and computes their orders by descent.
The starting states for these examples are fixed in the checker.
The proof is independent of the examples.

Each certificate has five tab-separated columns.
The checker reads the two parts of the $\sm{DDN}$ table consecutively, with a single header.
The first row contains the marker \texttt{P}, the kind of lift, two triples of search weights and the number of states.
A line beginning with \texttt{S} gives a state number, a search potential, the concatenated vertices of the frame and the letters $f_s$, with a dash for the identity.
A line beginning with \texttt{T} gives a source number, a demand, a target number and the realizing list.
The checker verifies the frames, the rotation orbits, the moves and the closing condition.
For the improved lengths it computes fresh potentials from zero as in Lemma \ref{lem:game}.

To find the moves we used shortest paths for each demand and iterated a potential on the states.
The search used single-letter weights, before the correction for adjacent letters.
For $\sm{DN}$ the weights on the output and on each input were $(8,11,11)$ and $(19,30,16)$, respectively.
For $\sm{DDN}$ they were $(190,300,160)$ and $(616,847,847)$.
This gives a cost factor of $7.7$ per round.
Changing the accounting on the same moves yields $192/25$.
Verification needs neither the search program nor an optimality assumption.

The file \texttt{E021Period.lean} proves the order divisibility from the orbit equations, the correction in the kernel under the branching hypothesis, and the uniform bound for the final correction in Proposition \ref{prop:lift}.
It also proves the cost bound from the edge inequalities and derives the uniform lower bound from the two lift inequalities and the starting and length estimates.
It uses an abstract right action with a section cocycle.
The concrete group, the finite certificate checks and the upper bound are outside the formalization.
The accompanying Lake configuration specifies the version of Mathlib.

\begin{remark}
    In the discussion following Question 10.2 of the preprint \cite{Br2023}, Bradford attributes a linear lower bound for the Grigorchuk group to \cite[Theorem 7.8]{BaSu2001}.
    For the first group the return parameter in that theorem gives the square-root bound, as noted in the introduction.
    Theorem \ref{thm:main} proves the linear bound and improves it.
    Petschick \cite{Pe2023} constructed other groups of much slower period growth.
    The exponent $3/2$ for the upper bound on $\pi$ also occurs in the discussion of co-context-free groups in \cite[p.~43]{BiBoIsPe2026}.
    We do not know whether $\log\pi(n)/\log n$ has a limit.
\end{remark}

\end{document}